\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,mathrsfs}
\usepackage[a4paper,margin=29mm,headheight=14pt]{geometry}
\usepackage{microtype,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,pdftitle={A determinant polarization for a rank-two PT moduli space},
 pdfauthor={Bingyu Xia},
 pdfsubject={Research note on PT moduli on a quadric-quartic Calabi-Yau threefold}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\cO}{\mathcal O}
\newcommand{\cE}{\mathcal E}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cW}{\mathcal W}
\newcommand{\cA}{\mathcal A}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\GG}{\mathbb G}
\newcommand{\LL}{\mathbb L}
\newcommand{\cH}{\mathcal H}
\newcommand{\sExt}{\mathcal E\!xt}
\newcommand{\sHom}{\mathcal H\!om}
\newcommand{\Ldef}{L_{\mathrm{def}}}
\newcommand{\Ltheta}{L_{\theta}}
\newcommand{\upt}{u_{+}}
\newcommand{\utheta}{u_{\theta}}
\newcommand{\grtwo}{\operatorname{gr}_{2\mathrm G}}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Quot}{Quot}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\hd}{hd}

\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\length}{length}

\DeclareMathOperator{\Cl}{Cl}
\newcommand{\PT}{\mathrm{PT}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\num}{\mathrm{num}}

\title[Determinant polarization of a rank-two PT moduli space]
{A determinant polarization\newline
for a rank-two PT moduli space\newline
on a quadric--quartic Calabi--Yau threefold}
\author{Bingyu Xia}
\newcommand{\authoraffiliation}{Foresight Quantum, Shanghai, China}
\newcommand{\revisiondate}{Revised 16 December 2026}
\date{}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  \vspace{.55\baselineskip}%
  {\large\authors\par}
  \vspace{.25\baselineskip}%
  {\small\authoraffiliation\par}
  \vspace{.55\baselineskip}%
  {\small\revisiondate\par}
  \endgroup
}
\makeatother

\begin{document}
\begin{abstract}
Let $X\subset\PP^5$ be a smooth complete intersection of a quadric and a
quartic, with hyperplane class $H$. We prove that the moduli space
of PT objects of class $v=4[\cO_X(-H)]-2[\cO_X(-2H)]-[k_x]$ is
projective. More precisely, the determinant of
$16[\cO_X]-15(1-[\cO_X(-H)])^3$ is ample relative to the
restriction morphism of Pavel and Tajakka. The odd Euler
characteristic of $v$ precludes strict PT semistability, although
the underlying rank-two sheaf can be strictly $2$-Gieseker
semistable. In this case its two rank-one factors determine
degree-eight curves of genera $(9,8)$ or $(9,9)$. We show that
every degree-eight Cohen--Macaulay curve attaining the genus bound of nine is
a linear section of $X$. For the pair $(9,9)$ the first cohomology
of the PT object has length one. For a fixed ordered pair of ideals and
a fixed point on the quotient curve, the extensions form a
$\PP^5$, even for repeated factors or nonreduced
curves. On each such space the determinant pulls back to
$\cO_{\PP^5}(8)$.
\end{abstract}
\maketitle

\section{Introduction}

A PT-stable complex $E$ of positive rank on a threefold can have
a strictly $2$-Gieseker semistable sheaf $F=\cH^0(E)$. This distinction affects
the geometry of the restriction morphism on the PT moduli space.
When rank and degree are coprime, $F$ is slope stable. Pavel and
Tajakka prove projectivity in that case by studying quotients of
$\sExt^1(F,\cO_X)$ for fixed $F$ \cite[Theorem~5.10]{PT}.
In rank two and degree zero, the restriction morphism can contract
whole families in which $F$ varies through extensions of rank-one
sheaves. We compute a relative polarization in an example where
both kinds of fibres occur.

Let $X$ be a smooth complete intersection of a quadric and a
quartic over $\CC$. Fix a closed point $x\in X$ and set
\begin{equation}\label{eq:data}
 \begin{gathered}
 X=X_{2,4}\subset\PP^5,\qquad H=\cO_X(1),\\
 v=4[\cO_X(-H)]-2[\cO_X(-2H)]-[k_x]\in K_{\num}(X).
 \end{gathered}
\end{equation}
The numerical class is independent of $x$. It has
$\ch(v)=(2,0,-2H^2,15[\mathrm{pt}])$. Its rank and degree have
greatest common divisor two, whereas its rank and Euler
characteristic are coprime. In particular $v$ is primitive, and
every PT-semistable object of class $v$ is stable
(Lemma~\ref{lem:stable}).

Write $M=M^{\PT}(v)$ for the coarse moduli space. We use the heart
\begin{equation}\label{eq:heart}
 \cA^+=\langle\Coh_{\geq2}(X),\Coh_{\leq1}(X)[-1]\rangle,
\end{equation}
where $\Coh_{\geq2}(X)$ consists of sheaves with no nonzero
subsheaf of dimension at most one. A PT object of class $v$ has
cohomology sheaves $F=\cH^0(E)$ and $T=\cH^1(E)$, with $F$
torsion-free and $T$ zero-dimensional. We call $T$ the defect of
$E$. Our convention for the PT phase is given in
Section~\ref{sec:prelim}.

For a family $\cE$ on $B\times X$, let $p$ and $q$ denote the
projections to $B$ and $X$, respectively. We use the determinant
\begin{equation}\label{eq:detconvention}
 \lambda_{\cE}(u)=\det Rp_*(\cE\otimes^{\LL}q^*u).
\end{equation}
We use two classes orthogonal to $v$ for the pairing
$(v,u)\mapsto\chi(vu)$. Set
\begin{equation}\label{eq:udef}
 h=1-[\cO_X(-H)],\qquad
 \upt=16[\cO_X]-15h^3,\qquad \Ldef=\lambda(\upt).
\end{equation}
For the restriction determinant, first choose $a$, then $n>a$,
then $m>n$, sufficiently large in that order as in
\cite[proof of Theorem~4.2, Proposition~4.15 and Proposition~5.5]{PT}.
For $D\in|aH|$ set
\begin{align}
 w={}&-\chi(v(m)[\cO_D])[\cO_X(nH)]
       +\chi(v(n)[\cO_D])[\cO_X(mH)],\notag\\
 \utheta={}&w[\cO_D],\qquad \Ltheta=\lambda(\utheta).\label{eq:utheta}
\end{align}
Both determinants descend to $M$, and $\Ltheta$ is semiample
\cite[Propositions~5.5 and~5.8]{PT}. For sufficiently divisible
$k>0$ we obtain a proper morphism with connected geometric fibres
\begin{equation}\label{eq:eta}
 \eta:M\longrightarrow Y,\qquad
 \Ltheta^k=\eta^*\cO_Y(1).
\end{equation}
Here $Y$ is the target of the Stein factorization of the
semiample morphism. It is finite over the projective image, hence
is a projective scheme. We take $k$ large enough that the induced
ample line bundle on $Y$ is very ample.

\begin{theorem}\label{thm:main}
For the data \eqref{eq:data}--\eqref{eq:eta}, the line bundle $\Ldef$
is $\eta$-ample. Consequently, for all sufficiently large integers $b$,
\[
 \Ldef\otimes\Ltheta^{kb}
 =\Ldef\otimes\eta^*\cO_Y(b)
\]
is ample, and $M$ is a projective scheme.
\end{theorem}

The choice $\chi(v)=15$ also constrains the fibres where $F$ is
strictly $2$-Gieseker semistable. Up to changes at finitely many
points, its factors are the ideals of two degree-eight curves.
If their arithmetic genera are $g_1,g_2$, the total length of
these changes and of $T$ is $g_1+g_2-17$. Since each genus is at
most nine \cite[Theorem~5.2(b)]{ZLiu}, at most one point of
length one can occur. The equality case of the genus bound
(Proposition~\ref{prop:extremal}) supplies a Koszul resolution
that determines where this length can occur.

For genera $(9,8)$ the objects are nonsplit extensions of one
ideal by the other. For genera $(9,9)$ the entire length occurs
in $T$. Fixing the support of $T$ and the order of the factors
gives a projective space of stable extensions. As the point moves,
these spaces form a projective bundle on the reduced support
curve. The restriction determinant has positive degree on the
base, so only finitely many of the spaces occur over a given
point of $Y$. Together with the Quot construction for stable $F$,
this gives a finite surjective cover of each fibre on which we
can check ampleness directly.

\subsection*{Relation to Bridgeland moduli}
Pavel and Tajakka also prove projectivity on the DT/PT wall in
the double-tilt setting without assuming coprimality
\cite[Theorem~6.7]{PT}. Theorem~\ref{thm:main} concerns the
interior of the PT chamber. In Section~\ref{sec:examples} we use
the comparison of Jardim, Lo, Maciocia and Martinez \cite{JLMM}
and the stability conditions of Shengxuan Liu \cite{SLiu} to
identify $M$ with a Bridgeland moduli space at finite parameters.

The distinction between properness and projectivity persists
in the general construction of moduli spaces over a distinguished
component of stability conditions \cite[Theorem~1.1 and
Section~1.7]{LLLMPSZ}. Toda describes wall crossing between
adjacent chambers analytically locally by Ext-quivers with
convergent potentials \cite[Theorem~6.1]{TodaCritical}. For the
class \eqref{eq:data}, the extension families are algebraic over
the support curves, which allows us to compute both determinants
as the support varies.

\section{PT stability and determinant line bundles}\label{sec:prelim}

\subsection{The phase convention}
Adjunction, the Lefschetz hyperplane theorem and the normal
sequence of $X$ give
\begin{equation}\label{eq:topology}
 H^3=8,\quad \omega_X\simeq\cO_X,\quad \Pic(X)=\ZZ H,
 \quad c_2(X)=7H^2,\quad \td_X=1+\frac7{12}H^2.
\end{equation}
We identify $H^3$ with $8[\mathrm{pt}]$ when writing Chern
characters. By weak Lefschetz and Poincar\'e duality the even
rational cohomology of $X$ is spanned by $1,H,H^2,H^3$.
Thus the four integrated Chern coordinates determine a numerical
class, and fixing that class fixes the rational Chern character. Expanding \eqref{eq:data} and applying Riemann--Roch
yields
\begin{equation}\label{eq:chv}
 \ch(v)=(2,0,-2H^2,15[\mathrm{pt}]),\qquad
 P_v(t)=\chi(v(t))=\frac83t^3-\frac{20}3t+15.
\end{equation}

Set $I_d(E)=\int_X H^d\ch(E)\td_X$. In Bayer's polynomial
stability formalism \cite{Bayer}, we take
\[
 Z_{\PT}(E)(m)=\sum_{d=0}^3\rho_d I_d(E)m^d,
 \qquad (\rho_0,\rho_1,\rho_2,\rho_3)=(1-2i,-1-i,-1+i,i).
\]
These coefficients satisfy the PT inequalities
$\arg\rho_2>\arg(-\rho_0)>\arg\rho_3>\arg(-\rho_1)$. In particular,
\[
 (I_0,I_1,I_2,I_3)(v)=\left(15,-\frac{20}3,0,16\right),\qquad
 Z_{\PT}(v)=15+\frac{20}3m+i\left(16m^3+\frac{20}3m-30\right).
\]
To compare the phases of positive-rank objects for $m\gg0$,
we order the following triples lexicographically, writing $r$
for the rank of each object.
\begin{equation}\label{eq:phaseorder}
 \left(\frac{H^2c_1}{r},\frac{H\ch_2}{r},-\frac{\chi}{r}\right).
\end{equation}
Thus among objects with the same first two entries, the one with
larger $\chi/r$ has smaller phase. This last comparison reverses
the Gieseker order and will determine which ideal can occur as
a subobject of a stable extension.

For torsion-free sheaves, $2$-Gieseker stability compares the
reduced Hilbert polynomials after omission of the constant term,
or equivalently the first two entries of \eqref{eq:phaseorder}.
We form the Jordan--H\"older graded sheaf modulo zero-dimensional
sheaves. Its representative will be fixed by taking the
$2$-closure. For a torsion-free sheaf $F$ this is the smallest
enlargement $F^{[2]}$ of homological dimension at most one with
$F^{[2]}/F$ zero-dimensional \cite[Definition/Proposition~4.10]{PT}.
The reflexive hull $F^{**}$ can be larger.

\begin{lemma}\label{lem:stable}
Every PT-semistable object of class $v$ is stable. Its coarse moduli
space $M$ is a proper algebraic space of finite type over $\CC$.
\end{lemma}
\begin{proof}
The limiting phase of a nonzero rank-zero object in $\cA^+$ is
one of $\arg\rho_2$, $\arg(-\rho_1)$ and $\arg(-\rho_0)$. All
three differ from $\arg\rho_3$. A proper equal-phase filtration
of an object of class $v$ would therefore have two rank-one
factors. For either factor $A$, the coefficients of $m^5,m^4,m^3$
in $\Im(Z_{\PT}(A)\overline{Z_{\PT}(v)})$ must vanish. Solving in
that order gives
\[
 I_2(A)=0,\qquad I_1(A)=-10/3,\qquad \chi(A)=15/2.
\]
This contradicts integrality of $\chi(A)$, as in
\cite[Lemma~5.7]{PT}. Lo's moduli theorem
\cite[Theorem~1.1]{LoModuli} now gives the assertion about $M$.
\end{proof}

\subsection{The underlying sheaf and its dual quotients}
For a PT-semistable object $E$ of positive rank, the sheaf $F$
is torsion-free and $2$-Gieseker semistable. Moreover, $T$ is
zero-dimensional and $\Hom(Q[-1],E)=0$ for every zero-dimensional
sheaf $Q$ \cite[Proposition~5.3]{PT}. Applying $\Hom(Q[-1],-)$ to
$T[-2]\to F\to E$ gives the first of the following assertions.
\begin{equation}\label{eq:depth}
 \Ext^1(Q,F)=0\quad\text{for every zero-dimensional }Q,
 \qquad \hd(F)\leq1,\qquad F=F^{[2]}.
\end{equation}
Indeed, the vanishing and torsion-freeness give depth at least two
at closed points. At codimension-two points torsion-freeness
already gives depth at least one. Regularity of $X$ then implies
the bound on homological dimension, hence the equality with the
$2$-closure.

Write $F^*=\sHom(F,\cO_X)$ and $F^\vee=R\sHom(F,\cO_X)$.
For a zero-dimensional sheaf $T$ put $D(T)=\sExt^3(T,\cO_X)$,
so $T^\vee=D(T)[-3]$. The following form of the dual quotient
description \cite{LoQuot,BR} will also be used for rank-one $F$.

\begin{lemma}\label{lem:dual}
Let $F$ be torsion-free with $\hd(F)\leq1$, and set
$S_F=\sExt^1(F,\cO_X)$. Then
\begin{equation}\label{eq:dualquot}
 \Ext^2(T,F)\simeq\Hom(S_F,D(T)).
\end{equation}
For the triangle $F\to E\to T[-1]$ corresponding to $q:S_F\to D(T)$,
the vanishing $\Hom(Q[-1],E)=0$ for all zero-dimensional $Q$ is
equivalent to surjectivity of $q$.
\end{lemma}
\begin{proof}
Dualizing a morphism $T[-2]\to F$ gives a map
$F^\vee[1]\to D(T)$. The truncation triangle
\[
 F^*[1]\longrightarrow F^\vee[1]\longrightarrow S_F
 \longrightarrow F^*[2]
\]
identifies such maps with maps $S_F\to D(T)$, since negative Ext
groups between sheaves vanish. This proves \eqref{eq:dualquot}.
The dual triangle of $F\to E\to T[-1]$ has
$\cH^2(E^\vee)=\coker q$ and $\cH^i(E^\vee)=0$ for $i>2$.
A second application of duality gives
\[
 \Hom(Q[-1],E)\simeq\Hom(\coker q,D(Q)).
\]
If $\coker q$ is nonzero, we may take $Q=D(\coker q)$ on the
right. Thus the vanishing for all $Q$ is equivalent to
$\coker q=0$.
\end{proof}

\subsection{Descent and the sign of the determinant}
On the $\GG_m$-gerbe of stable objects over $M$, the scalar $t$
acts on $\lambda(u)$ by $t^{\chi(vu)}$. In our case
\begin{equation}\label{eq:weights}
 \chi(vh^3)=16,\qquad \chi(v\upt)=0,\qquad
 \chi(v\utheta)=0.
\end{equation}
Thus both line bundles descend. We will also use a universal
family on $M\times X$. For any closed point $x_0\in X$, the line
bundle
\[
 \mathcal N=\lambda([\cO_X])\otimes\lambda([k_{x_0}])^{-7}
\]
has weight $15-7\cdot2=1$. Tensoring the universal complex on
the gerbe by $\mathcal N^{-1}$ cancels its scalar action and
gives the required descent. A different choice of universal
family amounts to a twist from $M$, which leaves both
determinants unchanged by \eqref{eq:weights}.

In the notation of \cite[Section~5.2]{PT},
\[
 v_0(v)=-\chi(vh^3)[\cO_X]+\chi(v)h^3=-\upt.
\]
Both papers use \eqref{eq:detconvention}, so $\Ldef$ is the dual
of the line associated to $v_0(v)$. The two inversions in
\eqref{eq:dualsign} explain this choice of sign. The example in
Section~\ref{sec:examples} gives degree $16$ on a line of
quotients.

For the restriction class, the difference
$P_v(n)-P_v(n-a)-P_v(m)+P_v(m-a)$ equals
$\rk w=8a(n-m)(m+n-a)$. Multiplying by $[\cO_D]$ gives
\begin{equation}\label{eq:dtheta}
 \rk\utheta=0,\quad c_1(\utheta)=-d_\theta H,\qquad
 d_\theta=8a^2(m-n)(m+n-a)>0.
\end{equation}

\section{The graded sheaf on a fibre of the restriction morphism}\label{sec:budget}

The restriction determinant controls the graded sheaf even when
the underlying sheaf varies. We first pass from families on
curves to the whole fibre. In what follows we only need fibres
over closed points of $Y$.

\begin{lemma}\label{lem:invariant}
For $z\in Y(\CC)$, the isomorphism class of
$G=\grtwo(\cH^0(E))^{[2]}$ is constant on the closed points of
$N=\eta^{-1}(z)$.
\end{lemma}
\begin{proof}
For a family on a smooth proper connected curve, the graded
closure is constant if the restriction determinant has degree
zero \cite[Proposition~5.5(b)]{PT}. To apply this result, take a
projective modification of each irreducible component of $N_{\red}$
by Chow's lemma, retaining the irreducible component that
dominates its target. We can join two points on any one of these covers
by a chain of curves. By choosing points over the intersections
of consecutive components and normalizing the curves, we obtain
a chain of maps from smooth projective curves to $N$ joining any
two prescribed closed points. Pull back the universal family to
each curve. Equation~\eqref{eq:eta} gives degree zero throughout
the chain, so the graded closures agree at its endpoints.
\end{proof}

If $F$ is $2$-Gieseker stable, then $G=F$ by \eqref{eq:depth}.
Otherwise take a saturated Jordan--H\"older filtration
$0\subset J_1\subset F$ for $2$-Gieseker stability and write
$J_2=F/J_1$. The factors are torsion-free of rank one. Their first
two reduced coefficients agree with those of $F$, so
$c_1(J_i)=0$ and $H\ch_2(J_i)=-8$. Here we use $\Pic(X)=\ZZ H$.
Thus $J_i^{**}\simeq\cO_X$, and we can regard $J_i$ as an ideal.

Removing the maximal zero-dimensional subsheaf of $\cO_X/J_i$
gives the structure sheaf of a pure degree-eight curve $C_i$.
Such a curve is Cohen--Macaulay, so its ideal has homological
dimension at most one. Hence $J_i^{[2]}=I_{C_i}$ and
$G=I_{C_1}\oplus I_{C_2}$. Each ideal has only scalar
endomorphisms, as one sees by taking double duals. Krull--Schmidt
uniqueness in $\Coh(X)$ therefore recovers the unordered pair of
ideals from $G$. An isomorphism of two such ideals extends to a
scalar automorphism of $\cO_X$, so it also identifies their
embedded curves. Put
\[
 n_i=\length(I_{C_i}/J_i),\qquad
 l=\length\cH^1(E),\qquad g_i=p_a(C_i).
\]
Since $\chi(I_{C_i})=g_i-1$ and
$15=\chi(J_1)+\chi(J_2)-l$, we obtain
\begin{equation}\label{eq:budget}
 n_1+n_2+l=g_1+g_2-17\geq0.
\end{equation}

Every effective surface on $X$ has degree a positive multiple
of eight by \eqref{eq:topology}. In particular $X$ contains no
plane or quadric surface. The bound of \cite[Theorem~5.2(b)]{ZLiu}
therefore gives $p_a(C)\leq G(d)$ for a one-dimensional closed
subscheme of degree $d\leq8$, even in the presence of
zero-dimensional structure, where
\begin{equation}\label{eq:genustable}
\begin{array}{c|rrrrrrrr}
 d&1&2&3&4&5&6&7&8\\\hline
 G(d)&0&0&1&3&3&4&6&9
\end{array}
\end{equation}
It follows that the unordered pair of genera is $(9,8)$ or
$(9,9)$. The first pair leaves no length in \eqref{eq:budget}.
For the second, a priori either a factor $J_i$ has colength one
in its closure or $\length T=1$. To distinguish these possibilities
we need the equality case of the genus bound.

In Sections~\ref{sec:quot}--\ref{sec:ci} we construct the following
finite covers. For type C the disjoint union runs over the possible
support points and orders of the two factors.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Type & Graded closure & Finite cover of $N$\\
\midrule
S & A $2$-Gieseker stable sheaf $F$ & $\Quot_X(S_F,l)\times_M N$\\[3pt]
U & $I_{C_1}\oplus I_{C_2}$, genera $(9,8)$ &
    $\PP\Ext^1(I_{C_2},I_{C_1})$\\[3pt]
C & $I_{C_1}\oplus I_{C_2}$, genera $(9,9)$ &
    $\coprod_{(i,j,y)}\PP^5$\\
\bottomrule
\end{tabular}
\end{center}

\section{Degree-eight curves at the genus bound}\label{sec:curves}

A linear section of $X$ by a $\PP^3$ has degree eight and
arithmetic genus nine. For the role of these sections in the
study of smooth subcanonical curves, see
\cite[Example~4.6 and the opening of Section~5]{BHM}.
The ideals in type C can come from reducible or nonreduced curves.
We prove the converse in this generality to obtain the resolution
\eqref{eq:koszul} for both factors.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:extremal}
Let $C\subset X$ be a Cohen--Macaulay curve of degree eight.
Then $p_a(C)\leq9$. The following conditions are equivalent.
\begin{enumerate}
 \item $p_a(C)=9$.
 \item $C=X\cap\Lambda$ as schemes for a linear
       $\Lambda\simeq\PP^3\subset\PP^5$.
 \item Two hyperplanes cut out $C$ on $X$ as a complete intersection.
\end{enumerate}
\end{proposition}

We use the good projections and residual sequences of
\cite[Propositions~3.2, 3.15 and Lemmas~3.14, 4.1, 4.2, 5.3, 5.5]{ZLiu}.
The following observation treats all cases in which projection
produces a hyperplane residual of small degree.

\begin{lemma}\label{lem:residual}
Suppose $\deg C=8$, $p_a(C)=9$, and a hyperplane $L\subset\PP^5$
gives a residual sequence
\[
 0\longrightarrow\cO_{C_1}(-1)\longrightarrow\cO_C
 \longrightarrow\cO_{C_2}\longrightarrow0,
 \qquad C_2=C\cap L,
\]
with $1\leq d_1=\deg C_1\leq4$. Then $C$ is contained in a linear
$\PP^3$.
\end{lemma}
\begin{proof}
Taking Euler characteristics gives
$9=p_a(C_1)+p_a(C_2)+d_1-1$. For $d_1=1,2,3,4$ the right side is
bounded above by $6,5,6,9$, respectively, by \eqref{eq:genustable}.
Equality forces both curves to have degree four and genus three.

We claim that each is a plane quartic. If we remove a
zero-dimensional part of length $e$ from either curve, the
remaining pure curve has genus $3+e$. A good projection to
$\PP^3$ cannot decrease the genus. The plane genus bound in
degree four is three, attained only by a plane quartic
\cite[Lemma~5.3]{ZLiu}. Hence $e=0$ and the projection is an
isomorphism onto a plane quartic. It preserves $\cO(1)$, which
has three independent sections on that quartic, so the original
curve also spans a plane.

The residual sequence of ideals in $\PP^5$ is
\[
 0\longrightarrow I_{C_1}(-1)\longrightarrow I_C
 \longrightarrow I_{C_2/L}\longrightarrow0.
\]
Since $H^0(\cO_{C_1})=\CC$, we have
$H^0(I_{C_1})=H^1(I_{C_1})=0$. After twisting by one we find
$h^0(I_C(1))=h^0(I_{C_2/L}(1))=2$. The two independent linear
forms cut out a $\PP^3$ containing $C$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:extremal}]
The bound follows from \eqref{eq:genustable}. Suppose $p_a(C)=9$.
We first show that $C$ lies in a $\PP^3$. It cannot lie in a
plane, since a plane curve of degree eight would force both
defining equations of $X$ to vanish on the plane.

The local embedding dimension of a subscheme of the smooth
threefold $X$ is at most three. We can therefore take a general
good projection $\pi:C\to C'\subset\PP^3$. By
\cite[Lemmas~3.14 and~5.5]{ZLiu}, its image is nonplanar and
we have an exact sequence
\begin{equation}\label{eq:projection}
 0\longrightarrow\cO_{C'}\longrightarrow\pi_*\cO_C
 \longrightarrow T_0\longrightarrow0,\qquad \dim T_0\leq0.
\end{equation}
The projection preserves degree and pulls $\cO_{C'}(1)$ back to
$\cO_C(1)$. Thus $\deg C'=8$ and
$p_a(C')=9+\length T_0$. The injection in \eqref{eq:projection}
also implies purity of $\cO_{C'}$, since $\pi$ is finite and
$\cO_C$ is pure.

\smallskip
\noindent\emph{The first wall.}
Consider tilt stability on $\PP^3$ along the line $\beta=-\sqrt8$.
If $I_{C'}$ remained semistable for every $\alpha>0$,
\cite[Lemma~4.2]{ZLiu} would give
\[
 p_a(C')\leq\frac{2\cdot8^2}{3\sqrt8}
       +\left(\frac{\sqrt8}{3}-2\right)8+1
 =16\sqrt2-15<8.
\]
This contradicts $p_a(C')\geq9$. Starting at large volume and
decreasing $\alpha$, we therefore meet a first actual wall by
local finiteness. The semicircular walls for $\beta<0$ are nested
\cite[Proposition~2.8(b),(c)]{ZLiu}. Any wall exterior to this
one would cross the same vertical line at a larger value of
$\alpha$. Here $b_8=-\sqrt8$ in the notation of
\cite[Proposition~3.2]{ZLiu}. In particular part~(c) applies
at this wall and gives the full hypersurface section in the
residual sequence when the subobject is not a line bundle.

The destabilizing subobject is $\cO(-j)$ or $I_{C''}(-j)$ with
$j\in\{1,2\}$. In the latter case the residual degree $d''$ is
positive and satisfies
\begin{equation}\label{eq:residualdegree}
 d''<\min\{8-j^2/2,\ 8+j^2/2-4j\}.
\end{equation}
For $j=1$ this gives $d''\leq4$. The residual sequence lifts
to $C$ by \cite[Proposition~3.15]{ZLiu}, and
Lemma~\ref{lem:residual} gives the desired containment.
For $j=2$ we would have $d''=1$, so the lifted sequence would
give $p_a(C)\leq G(1)+G(7)+2-1=7$.

\smallskip
\noindent\emph{The quadric containing the image.}
In the line bundle case nonplanarity rules out $\cO(-1)$.
The subobject $\cO(-2)$ places $C'$ on a quadric $Q$.
The quotient $I_{C'}/\cO(-2)=I_{C'/Q}$ is semistable on
the wall, so \cite[Lemma~4.1]{ZLiu} gives
\[
 p_a(C')\leq\frac{8^2}{4}-8+1=9.
\]
Consequently $T_0=0$ and $\pi$ is an isomorphism.

On a smooth $Q$ the curve is Cartier of bidegree $(s,t)$.
The equations $s+t=8$ and $(s-1)(t-1)=9$ give $s=t=4$.
On a quadric cone, $\Cl(Q)=\ZZ[\ell]$ for a ruling $\ell$ and
$H_Q=2[\ell]$. The Cohen--Macaulay condition makes $I_{C'/Q}$
rank-one reflexive on this normal surface. Its class is
$-8[\ell]=-4H_Q$, so $I_{C'/Q}\simeq\cO_Q(-4)$. In either case
a quartic cuts out $C'$ on $Q$. The Koszul resolution of this
$(2,4)$ complete intersection gives
$h^0(\cO_C(1))=h^0(\cO_{C'}(1))=4$. Hence at least two
independent linear forms vanish on $C$ in $\PP^5$.

If $Q=P\cup P'$ is a union of planes, the residual to $P$ lies
in $C'\cap P'$. Thus the degrees of the two plane sections add
up to at least eight. Taking a section of degree at least four
leaves a residual of degree at most four. If $Q=2P$, the
residual to $P$ lies in $C'\cap P$ itself, with the same bound
on its degree. A residual of degree zero would force $C'$ into
a plane by purity. Lifting the residual sequence and applying
Lemma~\ref{lem:residual} again gives $C\subset\PP^3$.

\smallskip
\noindent\emph{The scheme structure.}
Choose $\Lambda\simeq\PP^3$ containing $C$ and set $Z=X\cap\Lambda$.
The two defining equations of $X$ cannot both vanish identically
on $\Lambda$. A common surface component of their restrictions
would have degree at most four, whereas every surface in $X$
has degree at least eight. Thus $Z$ is a $(2,4)$ complete
intersection with Hilbert polynomial $8t-8$. Since $C$ has this
same polynomial, the inclusion $C\subset Z$ is an equality.
This proves (i)$\Rightarrow$(ii). Such a $\Lambda$ is cut out
by two hyperplanes, giving (iii), and adjunction gives
$\omega_C\simeq\cO_C(2H)$ and $p_a(C)=9$ in (iii).
\end{proof}

\section{Quot schemes for a fixed sheaf (type S)}\label{sec:quot}

\begin{lemma}\label{lem:2stable}
Let $F$ be torsion-free, $2$-Gieseker stable, and of homological
dimension at most one. Every zero-dimensional quotient
$S_F\twoheadrightarrow Q$ yields a PT-stable object
$F\to E\to D(Q)[-1]$.
\end{lemma}
\begin{proof}
Let $A\subset E$ be a nonzero proper subobject of $\cA^+$ and
write $R=E/A$. Then $\cH^0(A)$ embeds in $F$. If $A$ has rank
zero, it is a shifted sheaf. Lemma~\ref{lem:dual} excludes a
zero-dimensional sheaf in this position, and a one-dimensional
sheaf shifted by $[-1]$ has smaller limiting phase than $E$.

If $A$ has the same rank as $E$, then $\cH^0(R)$ is either pure
of dimension two or zero. In the first case $R$ has larger
limiting phase than $E$. In the second, $\cH^1(R)$ is a nonzero
quotient of $D(Q)$, so $R$ again has larger limiting phase.
Finally, at intermediate rank, $2$-Gieseker stability of $F$
gives a strict inequality at the first or second entry of
\eqref{eq:phaseorder} for $\cH^0(A)$. Subtracting the class of
$\cH^1(A)$ can only decrease the second entry and leaves the
first unchanged. Thus every such $A$ has smaller phase than $E$.
\end{proof}

Let $N$ be a fibre containing an object with $2$-Gieseker stable
underlying sheaf $F$. The graded closure at every closed point of
$N$ is $F$ by Lemma~\ref{lem:invariant}. Since it has just one
stable factor, each underlying sheaf is itself $2$-Gieseker
stable and equals its closure by \eqref{eq:depth}. Thus $F$ and
$l=\chi(F)-15$ are fixed. By Lemma~\ref{lem:dual} all closed
points of $N$ come from
\[
 Q_F=\Quot_X(S_F,l).
\]

Let $\cQ$ be the universal quotient on $Q_F\times X$. Its support
is finite over $Q_F$. Relative duality identifies
$\mathcal D(\cQ)=R\sHom(\cQ,\cO)[3]$ with a flat family of
zero-dimensional sheaves and commutes with base change. Dualizing
the universal quotient as in Lemma~\ref{lem:dual} gives a
relatively perfect family
\begin{equation}\label{eq:quotfamily}
 q^*F\longrightarrow\cE
 \longrightarrow\mathcal D(\cQ)[-1].
\end{equation}
Lemma~\ref{lem:2stable} gives a morphism $f_F:Q_F\to M$ on the
whole Quot scheme.

\begin{lemma}\label{lem:finitequot}
The morphism $f_F$ is finite and injective on geometric points.
\end{lemma}
\begin{proof}
On each geometric fibre of \eqref{eq:quotfamily} negative Ext
vanishing gives $\Hom(F,E)=\End(F)$. This space is one-dimensional
by stability of $F$. Thus $E$ determines the arrow $F\to E$ up to
a scalar. Taking the cone and dualizing recovers the quotient up
to an automorphism of its target, which absorbs the scalar.
Hence $f_F$ is injective on geometric points and quasi-finite.
It is proper because $Q_F$ is projective and $M$ is separated, so
it is finite.
\end{proof}

\subsection{The Pl\"ucker line bundle}
Let $\rho:Q_F\to\Sym^l X$ send a quotient to its support cycle.
Write
\[
 A_t=\det p_*\cQ(tH),\qquad
 B=\rho^*(\cO_X(H)^{(l)}),
\]
where $(l)$ denotes descent of the external product to the
symmetric power. We claim that
\begin{equation}\label{eq:norm}
 A_t=A_0\otimes B^t\quad(t\in\ZZ).
\end{equation}
Indeed, trivialize $\cO_X(H)$ near the finite support of a
quotient. A change of trivialization by $g$ acts by multiplication
on $p_*\cQ$. Its determinant is precisely the norm used to define
the support cycle. Replacing $g$ by $g^t$ raises this norm to
the $t$th power. This is an identity of polynomial laws, so
\eqref{eq:norm} holds over nonreduced bases as well. See Rydh's
construction in \cite[Appendix~B]{FR}.

Both $\upt$ and $\utheta$ are integral combinations of line
bundle classes $\cO_X(tH)$. For any such class
$u=\sum c_t[\cO_X(tH)]$, put $r(u)=\sum c_t$ and
$c_1(u)=s(u)H$. Equation~\eqref{eq:norm} gives
\[
 \lambda_{\cQ}(u)=A_0^{r(u)}\otimes B^{s(u)}.
\]
Since $\omega_X\simeq\cO_X$, relative Serre duality yields
\[
 \begin{gathered}
 Rp_*(\mathcal D(\cQ)\otimes^{\LL}q^*u)
 \simeq\bigl(Rp_*(\cQ\otimes^{\LL}q^*u^\vee)\bigr)^\vee,\\
 \lambda_{\mathcal D(\cQ)}(u)=\lambda_{\cQ}(u^\vee)^{-1}.
 \end{gathered}
\]
The shift in \eqref{eq:quotfamily} contributes a second inverse
to the determinant, while the fixed sheaf $F$ contributes a
constant line. Up to this constant line we have, for
$\chi(vu)=0$,
\begin{equation}\label{eq:dualsign}
 f_F^*\lambda(u)=\lambda_{\cQ}(u^\vee),
\end{equation}
and in particular, by \eqref{eq:dtheta},
\begin{equation}\label{eq:quotdet}
 f_F^*\Ldef=A_0^{16},\qquad f_F^*\Ltheta=B^{d_\theta}.
\end{equation}

For $t\gg0$ the Grassmannian embedding of the Quot scheme pulls
the Pl\"ucker line bundle back to $A_t$ \cite{Nitsure}. Choose a
sufficiently large integer $q$ divisible by $k$. Combining
\eqref{eq:norm} and \eqref{eq:quotdet} gives
\begin{equation}\label{eq:plucker}
 f_F^*(\Ldef\otimes\Ltheta^{16q})=A_{qd_\theta}^{16},
\end{equation}
which is ample since $d_\theta>0$.

Now take $T_N=Q_F\times_M N$. It is a closed subscheme of $Q_F$
and finite over $N$. Its image contains every closed point and
is closed, hence equals $N$. On $T_N$ the factor
$\Ltheta^{16q}$ pulls back to the trivial line bundle by
\eqref{eq:eta}. Thus \eqref{eq:plucker} proves ampleness of the
pullback of $\Ldef|_N$. The choice of $q$ can depend on $F$
because we work on one fibre at a time.

\section{Extensions of ideals of unequal genera (type U)}\label{sec:unequal}

Let $A=I_{C_A}$ and $B=I_{C_B}$ be the ideals of the two curves,
with $p_a(C_A)=9$ and $p_a(C_B)=8$. Then $\chi(A)=8$ and
$\chi(B)=7$. Equation~\eqref{eq:budget} forces $T=0$ and both
factors to equal their closures. Since $7<15/2$, a subobject
isomorphic to $B$ would have larger phase than $E$. Hence $E=F$
is a nonsplit extension
\begin{equation}\label{eq:unequalextension}
 0\longrightarrow A\longrightarrow F\longrightarrow B
 \longrightarrow0.
\end{equation}

\subsection{Rank-one subobjects}
We record the part of the stability argument common to types U
and C. Suppose $F$ is an extension of two Cohen--Macaulay curve
ideals of degree eight, $T$ is zero-dimensional and $E$ has
class $v$. Assume $\Hom(Q[-1],E)=0$ for all zero-dimensional $Q$.
As in Lemma~\ref{lem:2stable}, subobjects of rank zero or two
have smaller phase. The sheaf $F$ is $2$-Gieseker semistable,
since its two factors have the same first two reduced coefficients.
Thus a destabilizing subobject $E'$ must have rank one and equality
in both coefficients.

Write $G=\cH^0(E')\subset F$ and $U=\cH^1(E')$. The first
equality gives $c_1(G)=0$, whence $H\ch_2(G)\leq-8$ by
semistability. With $d_U=H\ch_2(U)\geq0$, the second gives
\begin{equation}\label{eq:rankonecoefficients}
 -8=H\ch_2(E')=H\ch_2(G)-d_U\leq-8-d_U.
\end{equation}
It follows that $U$ is zero-dimensional and $G$ is an ideal of
degree eight, since $G^{**}\simeq\cO_X$. A nonzero map from $G$
to either factor is a scalar on reflexive hulls. It identifies
$G$ with a subideal of finite colength because the degrees agree.

In particular, suppose the underlying extension
$0\to I\to F\to J\to0$ is nonsplit. If $G\to J$ were nonzero,
the vanishing $\Ext^1(J/G,F)=0$ would extend $G\to F$ to a
splitting $J\to F$. Here $F$ has homological dimension at most
one, as both ideals do. Thus $G\subset I$. The finite-length
quotient $I/G$ embeds in $\cH^0(R)$ for $R=E/E'$ in the heart,
so $G=I$. The cohomology sequence now reads
\[
 0\longrightarrow J\longrightarrow\cH^0(R)\longrightarrow U
 \longrightarrow T\longrightarrow\cH^1(R)\longrightarrow0.
\]
If $K=\ker(U\to T)$, then $\Ext^1(K,J)=0$. A nonzero $K$ would
therefore embed in $\cH^0(R)$, which is impossible. We conclude
that $\cH^0(R)=J$ and $U\hookrightarrow T$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:unequal}
Every nonsplit extension \eqref{eq:unequalextension} is PT stable.
\end{lemma}
\begin{proof}
Since $\hd(F)\leq1$, we have $\Hom(Q[-1],F)=0$ for every
zero-dimensional $Q$. Apply the preceding argument with
$I=A$, $J=B$ and $T=0$. It gives $U=0$ and $E'=A$ for any
potentially destabilizing subobject. But $\chi(A)=8>15/2$, so
$A$ has smaller phase.
\end{proof}

\subsection{The extension space}
We have $\Hom(A,B)=\Hom(B,A)=0$. Indeed, an inclusion of either
ideal in the other would have zero-dimensional cokernel. This
cokernel would be a subsheaf of the structure sheaf of a pure
curve, forcing equality of the ideals despite their different
Euler characteristics. In particular $\Hom(A,F)=\CC$, and for
a nonsplit extension $\Hom(B,F)=0$.

Put $V=\Ext^1(B,A)$, which is nonzero whenever type U occurs.
We use $\PP(V)$ to parametrize lines in $V$. The universal
extension has subobject $\cO_{\PP(V)}(1)\boxtimes A$ and quotient
the constant family with fibre $B$. By Lemma~\ref{lem:unequal}
it defines $f:\PP(V)\to M$. The inclusion of $A$ is unique up
to scalar, and $B$ is simple, so $F$ determines its projective
extension class. Thus $f$ is finite and injective on geometric
points as in Lemma~\ref{lem:finitequot}.

Only the subobject contributes a nonconstant determinant. Its
exponent is $\chi(Au)$, giving
\begin{equation}\label{eq:unequaldet}
 f^*\Ldef=\cO_{\PP(V)}(16\cdot8-15\cdot8)=\cO_{\PP(V)}(8),
 \qquad f^*\Ltheta=\cO_{\PP(V)}.
\end{equation}
Indeed $[A]-[B]=[k_x]$ numerically, so $\rk\utheta=0$ implies
$\chi(A\utheta)=\chi(B\utheta)$. Their sum is zero. It follows
that $\eta f$ is constant. Conversely, every closed point of the
fibre $N$ met by $f$ has graded closure $A\oplus B$ and hence
arises from \eqref{eq:unequalextension}. We have a finite
surjection $\PP(V)\to N$ with ample pullback of $\Ldef$.

\section{Two genus-nine factors and a point (type C)}\label{sec:ci}

Fix a graded closure $I_1\oplus I_2$, where $I_i=I_{C_i}$ and
$p_a(C_i)=9$. By Proposition~\ref{prop:extremal}, two hyperplanes
$s_i,t_i$ cut out $C_i$ on $X$. The curves may coincide, share
components or be nonreduced. In all cases we have
\begin{equation}\label{eq:koszul}
 0\longrightarrow\cO_X(-2H)\xrightarrow{(-t_i,s_i)}
 \cO_X(-H)^2\longrightarrow I_i\longrightarrow0.
\end{equation}
Thus $\chi(I_i)=8$, $\sExt^1(I_i,\cO_X)=\cO_{C_i}(2H)$,
$h^0(I_i(H))=2$ and $h^0(I_i(2H))=11$. Indeed the last two
numbers are $2h^0(\cO_X)-h^0(\cO_X(-H))$ and
$2h^0(\cO_X(H))-h^0(\cO_X)$ by the vanishing of intermediate
cohomology of the line bundles $\cO_X(tH)$. A nonzero map between
the ideals induces a scalar on reflexive hulls and hence an
inclusion, which must be an equality since their Hilbert
polynomials agree. Write $\epsilon_{ij}=\dim\Hom(I_j,I_i)$,
equal to one for equal ideals and zero otherwise. Applying
$\Hom(-,I_i)$ to the resolution of $I_j$ gives
$11-2\cdot2+\epsilon_{ij}$ for the dimension of the cokernel on
global sections. Since $H^1(I_i(H))=0$, this gives
\begin{equation}\label{eq:layerext}
 \dim\Ext^1(I_j,I_i)=7+\epsilon_{ij}.
\end{equation}

\subsection{Locating the length-one contribution}
Suppose $J_j$ has colength one in $I_j$. To rule this out we
show that any extension by $I_i$ then comes from an extension of
$I_j$ by $I_i$.

\begin{lemma}\label{lem:repair}
For every quotient $I_j\twoheadrightarrow k_y$ with kernel $J$,
the natural map
$\Ext^1(I_j,I_i)\to\Ext^1(J,I_i)$ is an isomorphism.
\end{lemma}
\begin{proof}
Apply $\Hom(-,I_i)$ to $0\to J\to I_j\to k_y\to0$.
Since $\Ext^1(k_y,I_i)=0$, it suffices to prove that
$\Ext^2(k_y,I_i)\to\Ext^2(I_j,I_i)$ is injective. By Serre
duality on $X$ this amounts to surjectivity of
\[
 \Ext^1(I_i,I_j)\longrightarrow\Ext^1(I_i,k_y).
\]
The target vanishes off $C_i$. At a point of $C_i$ the local
Koszul resolution makes it one-dimensional. Precomposing with
the connecting map from $H^0(I_j(2H))$ gives evaluation through
$I_j\twoheadrightarrow k_y$. This evaluation is surjective
because $I_j(2H)$ is a quotient of $\cO_X(H)^2$.
\end{proof}

Take a saturated filtration $0\to J_i\to F\to J_j\to0$ as in
Section~\ref{sec:budget}. We have $n_i+n_j+l=1$.
By \eqref{eq:depth} the inclusion $J_i\to F$ extends across
$J_i\subset I_i$. The extension is injective by torsion-freeness
of $I_i$, so $I_i/J_i$ embeds in the torsion-free sheaf $J_j$.
This forces $n_i=0$.

If $n_j=1$, Lemma~\ref{lem:repair} expresses $F$ as the pullback
of an extension $\overline F$ of $I_j$ by $I_i$ along $J_j\to I_j$.
We would then have
\[
 0\longrightarrow F\longrightarrow\overline F
 \longrightarrow k_y\longrightarrow0.
\]
As $\overline F$ is torsion-free, the connecting homomorphism
injects $\CC$ into $\Ext^1(k_y,F)$, contradicting
\eqref{eq:depth}. Thus the only possibility is
\begin{equation}\label{eq:onedefect}
 n_i=n_j=0,\qquad l=1,\qquad
 0\longrightarrow I_i\longrightarrow F\longrightarrow I_j
 \longrightarrow0,\qquad T\simeq k_y.
\end{equation}

\subsection{Stability of the defect}
Let $\alpha\in\Ext^2(k_y,F)$ be the class defining $E$ and let
$\alpha_j$ denote its image in $\Ext^2(k_y,I_j)$.
If $\alpha_j=0$, the projection $F\to I_j$ extends to a quotient
$E\twoheadrightarrow I_j$ in $\cA^+$. Its kernel has rank one,
the same first two reduced coefficients as $E$, and Euler
characteristic seven. It destabilizes $E$.

Suppose the sheaf extension in \eqref{eq:onedefect} is nonsplit.
We claim that $\alpha_j\ne0$ suffices for stability. Indeed, the
map $S_F\to D(k_y)$ corresponding to $\alpha$ is then nonzero,
hence surjective. Lemma~\ref{lem:dual} allows us to apply the
rank-one subobject argument of Section~\ref{sec:unequal}. A
potentially destabilizing $E'$ has $\cH^0(E')=I_i$ and
$U=\cH^1(E')\subset k_y$. If $U=0$, the subobject $I_i$ has
smaller phase since $\chi(I_i)=8$. If $U=k_y$, the quotient
is $I_j$ with the prescribed projection on zeroth cohomology.
This would imply $\alpha_j=0$.

When $F=I_1\oplus I_2$ with distinct ideals, stability requires
both components of $\alpha$ to be nonzero. Conversely, under this
condition a candidate $G=\cH^0(E')$ as in
\eqref{eq:rankonecoefficients} can map nontrivially to only one
summand. Otherwise its map to the second would extend across the
finite-colength inclusion in the first, contradicting
$\Hom(I_1,I_2)=0$. Taking the first summand to be the one
containing $G$, the same argument with $I_i/G$ and $U$ as above
excludes destabilization. This works even if the curves have a
common component. Each defect space $\Ext^2(k_y,I_i)$ is
one-dimensional on $|C_i|$ and zero elsewhere by
Lemma~\ref{lem:dual}. Thus $y$ must lie in $|C_1|\cap|C_2|$,
and the action of $(\CC^*)^2$ gives one isomorphism class for
each such $y$.

For $F=I\oplus I$, a change of basis takes every nonzero defect
vector to $(1,0)$. The object then splits as $E_y\oplus I$ with
$\chi(E_y)=7$. The first summand destabilizes it. The zero vector
also fails the quotient test. Hence repeated factors require a
nonsplit self-extension.

\subsection{Extensions at a fixed point}
For $y\in|C_j|$ let $E_{j,y}$ be defined by a nonzero class in
$\Ext^2(k_y,I_j)$, unique up to scalar, so that
\begin{equation}\label{eq:rankonedefect}
 I_j\longrightarrow E_{j,y}\longrightarrow k_y[-1].
\end{equation}
This class corresponds to a quotient
$\cO_{C_j}(2H)\twoheadrightarrow k_y$. Since $I_j$ is rank-one
$2$-Gieseker stable, Lemma~\ref{lem:2stable} gives PT stability
of $E_{j,y}$. In particular
\begin{equation}\label{eq:rankonesimple}
 \End(E_{j,y})=\CC.
\end{equation}
A stable object with $\alpha_j\ne0$ fits into an extension of
$E_{j,y}$ by $I_i$ in the heart, obtained by taking the quotient
of $E$ by $I_i$. To describe all these extensions, put
\[
 W_{ij,y}=\Ext^1(E_{j,y},I_i),\qquad
 V_{ji}=\Ext^1(I_j,I_i),\qquad
 a_y=\begin{cases}1&y\in|C_i|,\\0&y\notin|C_i|.\end{cases}
\]
Local duality and \eqref{eq:koszul} give
$\dim\Ext^2(k_y,I_i)=a_y$ and $\dim\Ext^3(k_y,I_i)=1+a_y$.
Applying $\Hom(-,I_i)$ to \eqref{eq:rankonedefect} yields
\begin{equation}\label{eq:extsequence}
\begin{aligned}
0\longrightarrow&\Hom(E_{j,y},I_i)\longrightarrow\Hom(I_j,I_i)
 \longrightarrow\Ext^2(k_y,I_i)\\
\longrightarrow&W_{ij,y}\longrightarrow V_{ji}
 \xrightarrow{\delta_y}\Ext^3(k_y,I_i).
\end{aligned}
\end{equation}

The last map is surjective even where $a_y$ jumps. To see this,
write $\alpha_y$ for the class defining $E_{j,y}$. The boundary
map for the resolution of $I_j$ identifies $\alpha_y$ with a
nonzero $\kappa_y\in\Ext^3(k_y,\cO_X(-2H))$. Indeed,
$\Ext^2(k_y,\cO_X(-H)^2)=0$, and the next map in degree three
vanishes since $s_j(y)=t_j(y)=0$. Let
$b_j:H^0(I_i(2H))\to\Ext^1(I_j,I_i)$ be the connecting map for
this resolution. Viewing a section $s$ as a morphism
$\cO_X(-2H)\to I_i$, naturality with compatible signs gives
\begin{equation}\label{eq:deltaevaluation}
 \delta_y\bigl(b_j(s)\bigr)=s_*(\kappa_y).
\end{equation}
By local duality the right side is the image of $s$ under
\[
 H^0(I_i(2H))\longrightarrow I_i(2H)\otimes k_y
 \xrightarrow{\ \sim\ }\Ext^3(k_y,I_i).
\]
Here the second arrow is induced by $\kappa_y$. Global generation
of $I_i(2H)$ proves surjectivity.

For $I_i\ne I_j$ the dimension of $W_{ij,y}$ is therefore
$a_y+7-(1+a_y)=6$. For $I_i=I_j=I$, the identity of $I$ maps to
$\alpha_y$, so $\Hom(I,I)\to\Ext^2(k_y,I)$ is an isomorphism.
In this case
\begin{equation}\label{eq:repeatedkernel}
 W_{ii,y}\simeq\ker\bigl(\Ext^1(I,I)\to\CC^2\bigr),
 \qquad \dim W_{ii,y}=8-2=6.
\end{equation}

Every nonzero class in $W_{ij,y}$ gives a stable extension
$0\to I_i\to E\to E_{j,y}\to0$ in the heart. Indeed, its image
in $V_{ji}$ is the class of the underlying sheaf extension.
If this image is nonzero, stability follows from
$\alpha_j=\alpha_y\ne0$. A nonzero class in the kernel can occur
only for distinct factors at a point of both curves. By
\eqref{eq:extsequence} it then comes from a nonzero class in
$\Ext^2(k_y,I_i)$, say $\gamma$. The boundary construction pulls
the extension defined by $\gamma$ back along $E_{j,y}\to k_y[-1]$.
Its middle term is the fibre product in the heart of the two
defect extensions over $k_y[-1]$. Thus the two components of
the defect are $\gamma$ and $\alpha_y$, both nonzero. The unique
projective kernel point gives the stable object with split
underlying sheaf. For repeated factors
\eqref{eq:repeatedkernel} excludes such a point.

For passage to families we also need the other Ext dimensions.
Equation~\eqref{eq:extsequence} gives $\Hom(E_{j,y},I_i)=0$.
Serre duality computes the third Ext group from
$\Hom(I_i,E_{j,y})=\Hom(I_i,I_j)$. Since
$\chi(E_{j,y},I_i)=\chi(I_j,I_i)-\chi(k_y,I_i)=1$, we obtain
\begin{equation}\label{eq:exttable}
\begin{array}{c|rrrr}
 &\dim\Ext^0&\dim\Ext^1&\dim\Ext^2&\dim\Ext^3\\\hline
 I_i\ne I_j&0&6&7&0\\
 I_i=I_j&0&6&8&1
\end{array}
\end{equation}
The entries are the dimensions of $\Ext^q(E_{j,y},I_i)$.
Negative degrees vanish in the heart and degrees above three
vanish by Serre duality.

\subsection{Varying the support}
We now let $y$ move on $B_j=(C_j)_{\red}$. Passing to the
reduction retains every geometric support point and will allow
us to deduce local freeness from the Ext dimensions. Let
$\Gamma_j\subset B_j\times X$ be the graph of the inclusion.
Restriction to the graph gives a quotient
\[
 q^*\cO_{C_j}(2H)\twoheadrightarrow
 \cQ_j=\cO_{\Gamma_j}\otimes p^*\cO_{B_j}(2H).
\]
The graph is a regular section of the smooth relative threefold
$B_j\times X\to B_j$. Its normal bundle has trivial determinant
since $\omega_X\simeq\cO_X$. Thus the relative dual of $\cQ_j$ is
$\mathcal T_j=\cO_{\Gamma_j}\otimes p^*\cO_{B_j}(-2H)$, and
dualizing the quotient gives a perfect family
\begin{equation}\label{eq:rankonefamily}
 q^*I_j\longrightarrow\cE_j\longrightarrow\mathcal T_j[-1].
\end{equation}

Set $K_{ij}=Rp_*R\sHom(\cE_j,q^*I_i)$. This complex is perfect
and commutes with derived base change. By \eqref{eq:exttable}
its fibre cohomology has constant dimensions. To see the role of
reducedness, represent $K_{ij}$ locally by a bounded complex of
vector bundles. Starting in the lowest degree, the cohomology
dimensions determine the ranks of the differentials successively.
Near any point a maximal minor of the given rank is invertible.
Splitting off the corresponding identity block leaves a block
that vanishes in every fibre. It is zero because $B_j$ is reduced.
Repeating this operation shows that the cohomology sheaves are
locally free and commute with base change. In particular,
\[
 \cW_{ij}=\cH^1(K_{ij})\quad\text{is a rank-six vector bundle on }B_j,
 \qquad \cW_{ij}\otimes k(y)=W_{ij,y}.
\]

Let $\pi_j:P_{ij}=\PP_{B_j}(\cW_{ij})\to B_j$ be the bundle of
lines. On $P_{ij}\times X$ put
$\cE'_j=(\pi_j\times1)^*\cE_j$ and
$\cA_i=\cO_{P_{ij}}(1)\boxtimes I_i$. The universal line gives
a section of $\pi_j^*\cW_{ij}\otimes\cO_{P_{ij}}(1)$. To realize
this section by an extension on the product, use derived base
change and the projection formula in the spectral sequence
\begin{equation}\label{eq:relativeextspectral}
 \begin{aligned}
 E_2^{p,q}
 &=H^p\bigl(P_{ij},
      \pi_j^*\cH^q(K_{ij})\otimes\cO_{P_{ij}}(1)\bigr)\\
 &\Longrightarrow
      \Ext^{p+q}_{P_{ij}\times X}(\cE'_j,\cA_i).
 \end{aligned}
\end{equation}
Since $\cH^q(K_{ij})=0$ for $q\leq0$, only $E_2^{0,1}$ contributes
to total degree one. All differentials entering or leaving this
term vanish, so the edge map is an isomorphism. The tautological
section therefore determines a universal extension
\begin{equation}\label{eq:universalextension}
 \cO_{P_{ij}}(1)\boxtimes I_i\longrightarrow\cE_{ij}
 \longrightarrow(\pi_j\times1)^*\cE_j.
\end{equation}
Taking ordinary cohomology sheaves gives
\begin{equation}\label{eq:extensionflatness}
 \begin{gathered}
 0\longrightarrow \cO_{P_{ij}}(1)\boxtimes I_i
 \longrightarrow\cH^0(\cE_{ij})
 \longrightarrow q^*I_j\longrightarrow0,\\
 \cH^1(\cE_{ij})\simeq(\pi_j\times1)^*\mathcal T_j,
 \end{gathered}
\end{equation}
where $q:P_{ij}\times X\to X$ is the projection. The end terms of
the short exact sequence are flat over $P_{ij}$, hence so is the
middle term. The first cohomology is flat as well, since it is a
line bundle on a graph over $P_{ij}$. The complex $\cE_{ij}$ is
perfect by \eqref{eq:universalextension}. Its fibres are the stable
extensions just described, giving a morphism $f_{ij}:P_{ij}\to M$.

\begin{lemma}\label{lem:cifinite}
The maps $f_{ij}$ are finite. For distinct ideals the two directions
$f_{12},f_{21}$ cover all closed points with graded closure
$I_1\oplus I_2$. For repeated ideals one direction suffices.
\end{lemma}
\begin{proof}
We recover $y$ from $\cH^1(E)$. For this fixed point the inclusion
$I_i\to E$ is unique up to scalar. For distinct ideals this follows
from $\Hom(I_i,E_{j,y})=\Hom(I_i,I_j)=0$. For repeated ideals $I_i=I_j=I$ the
connecting map from $\Hom(I,E_{i,y})=\CC$ sends a generator to the
class of the underlying self-extension. This class is nonzero
by \eqref{eq:repeatedkernel}, so again $\Hom(I_i,E)=\CC$.
The two ends of the extension are simple by
\eqref{eq:rankonesimple} and simplicity of $I_i$. Thus $E$
determines the projective class of the extension. Each $f_{ij}$
is injective on geometric points and finite by properness.

Conversely, \eqref{eq:onedefect} gives a filtration with one of
the two orders of the factors. By stability the defect projects
nontrivially to the quotient factor. The resulting extension of
$E_{j,y}$ by $I_i$ cannot split in the heart, since $E_{j,y}$
would destabilize $E$. Hence its class gives a point of $P_{ij}$.
For distinct ideals the object with split underlying sheaf occurs
in both orders at the corresponding kernel points. When the ideals
coincide there is only one order.
\end{proof}

\subsection{The determinants on the projective bundle}
The twist by $\cO_{P_{ij}}(1)$ in \eqref{eq:universalextension}
contributes the exponent $\chi(I_i u)$ to the determinant.
The other nonconstant term comes from $\mathcal T_j[-1]$ in
\eqref{eq:rankonefamily}. Restricting $u$ to the graph, tensoring
by $\cO_{B_j}(-2H)$ and inverting the determinant for the shift
gives, up to a constant line, for a perfect class $u$ with
$\chi(vu)=0$,
\begin{equation}\label{eq:cidetgeneral}
 f_{ij}^*\lambda(u)
 =\cO_{P_{ij}}\bigl(\chi(I_i u)\bigr)\otimes
 \pi_j^*\bigl(\cO_{B_j}(2\rk u)\otimes\det(u)|_{B_j}^{-1}\bigr).
\end{equation}
Here $\cO_{B_j}(t)=\cO_{B_j}(tH)$ is the restriction from $X$.
In particular $\chi(I_i\upt)=16\cdot8-15\cdot8=8$ and
$\chi(I_i\utheta)=0$, so
\begin{equation}\label{eq:cidet}
 f_{ij}^*\Ldef=\cO_{P_{ij}}(8)\otimes\pi_j^*\cO_{B_j}(32H),
 \qquad f_{ij}^*\Ltheta=\pi_j^*\cO_{B_j}(d_\theta H).
\end{equation}

Since $\pi_{j*}\cO_{P_{ij}}=\cO_{B_j}$, the sections defining
$\eta f_{ij}$ all come from $B_j$. By \eqref{eq:eta} and
\eqref{eq:cidet} they define a morphism $g_j:B_j\to Y$ with
\[
 \eta f_{ij}=g_j\pi_j,\qquad
 g_j^*\cO_Y(1)=\cO_{B_j}(kd_\theta H).
\]
The pullback has positive degree on every irreducible component
of $B_j$. Thus $g_j$ contracts no component, and properness makes
it finite onto its image.

Let $N=\eta^{-1}(z)$ be a fibre of type C. Its graded closure
fixes the two ideals up to order. For each order only the finitely
many points $y\in g_j^{-1}(z)$ can occur. Lemma~\ref{lem:cifinite}
therefore gives a finite surjection onto $N$ from the disjoint
union of the corresponding $\PP(W_{ij,y})$. On each copy of
$\PP^5$ the pullback of $\Ldef$ is $\cO_{\PP^5}(8)$.

\section{Relative ampleness}\label{sec:global}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The space $M$ is proper by Lemma~\ref{lem:stable}. Let $N$ be
the fibre of $\eta$ over a closed point $z\in Y$. By
Lemma~\ref{lem:invariant} and \eqref{eq:budget}, a single row of
the table in Section~\ref{sec:budget} applies to the whole fibre.
In type S, \eqref{eq:plucker} gives an ample line bundle on the
finite cover $Q_F\times_M N$. In types U and C, the corresponding
pullbacks are $\cO(8)$ on projective spaces by
\eqref{eq:unequaldet} and \eqref{eq:cidet}.

Ampleness descends under a finite surjection of proper algebraic
spaces \cite[Tag~0GFB]{Stacks}. This applies to the scheme-theoretic
fibre even if it is nonreduced. Thus $N$ is a scheme and
$\Ldef|_N$ is ample. Properness of $\eta$ now gives an open
neighbourhood of $z$ over which $\Ldef$ is relatively ample
\cite[Tag~0D3A]{Stacks}. These neighbourhoods cover $Y$, since
$Y$ is of finite type over $\CC$ and they contain every closed
point. Relative ampleness is local on the base, so $\Ldef$ is
$\eta$-ample.

It follows that $M$ is a scheme and $\eta$ is projective.
For $b\gg0$ the line bundle
$\Ldef\otimes\eta^*\cO_Y(b)=\Ldef\otimes\Ltheta^{kb}$ is ample
on $M$. As $M$ is proper, it is projective.
\end{proof}

\section{Examples and the Bridgeland chamber}\label{sec:examples}

\subsection{A line of quotients with stable underlying sheaf}
Let $\ell_1,\ell_2,\ell_3$ be general linear forms. Their common
zero locus $Y_0$ on $X$ consists of eight reduced points. Define
$F$ as the cokernel of
\[
 A=\begin{pmatrix}
 \ell_1&\ell_2\\\ell_2&\ell_3\\\ell_3&0\\0&\ell_1
 \end{pmatrix}:
 \cO_X(-2H)^2\longrightarrow\cO_X(-H)^4.
\]
The maximal minors generate $(\ell_1,\ell_2,\ell_3)^2$.
Thus $F$ is locally free away from $Y_0$ and has depth at least
two at every point of $Y_0$, so it is reflexive. Its resolution
gives $\ch(F)=(2,0,-2H^2,16[\mathrm{pt}])$ and $\chi(F)=16$.
The intermediate cohomology of line bundles on $X$ vanishes,
whence $H^0(F(-jH))=0$ for all $j\geq0$. A rank-one subsheaf
of nonnegative slope would extend by reflexivity to a nonzero
map $\cO_X(jH)\to F$ for some $j\geq0$. This proves slope
stability.

Fix $x\in Y_0$. The matrix vanishes at $x$, so the fibre of
$S_F$ there is $\CC^2$. Its length-one quotients at $x$ form a
$\PP^1$ of pairwise nonisomorphic stable objects of class $v$
by Lemmas~\ref{lem:2stable} and~\ref{lem:finitequot}. Each has
two nonzero cohomology sheaves, $F$ and $k_x$, and hence cannot
be a shift of a sheaf. The universal quotient on this line has
constant support and tautological quotient line $\cO_{\PP^1}(1)$.
Equation~\eqref{eq:dualsign} gives
\[
 \Ldef|_{\PP^1}=\cO_{\PP^1}(16),\qquad
 \Ltheta|_{\PP^1}=\cO_{\PP^1}.
\]

\subsection{A line of quotients with split underlying sheaf}
With the same linear forms, let $C_1=V(\ell_1,\ell_2)$ and
$C_2=V(\ell_1,\ell_3)$ on $X$. These smooth genus-nine curves
meet in $Y_0$. For $x\in Y_0$, consider the line of quotients
\[
 \cO_{C_1}(2H)\oplus\cO_{C_2}(2H)\twoheadrightarrow k_x.
\]
The two coordinate points give unstable objects. Every other
point gives a stable object with $\cH^0(E)=I_{C_1}\oplus I_{C_2}$.
The diagonal torus acts transitively on this open subset, so its
image in $M$ is a single point. This is precisely the point with
split underlying sheaf common to the two extension families in
Section~\ref{sec:ci}.

\subsection{Comparison at finite parameters}
In the conventions of Jardim, Lo, Maciocia and Martinez
\cite[Theorems~4.15 and~7.4]{JLMM}, the polynomial PT heart is
$\cA^+[1]$. Thus our object $E$ corresponds to $E[1]$ of class
$-v$. The integrated Chern coordinates before shifting are
\[
 \overline v=(H^3\rk v,H^2c_1(v),H\ch_2(v),\textstyle\int\ch_3(v))
 =(16,0,-16,15).
\]
To check the effect of the Todd factor in our polynomial charge,
write $c=H^2c_1/r$, $d=H\ch_2/r$ and $e=\int\ch_3/r$ for an
object of rank $r>0$. By \eqref{eq:topology},
\[
 I_3/r=8,\quad I_2/r=c,\quad I_1/r=d+14/3,
 \quad I_0/r=e+7c/12.
\]
The constant $14/3$ cancels in the second comparison, and the
last comparison is made only when $c$ agrees. Thus the order is
still lexicographic in $(c,d,-e)$. For rank-zero subobjects the
Todd factor preserves the leading phase, which already decides
the comparison with an object of positive rank.

In integrated coordinates the double-tilt charge is
\[
 Z_{\beta,\alpha,s}(A)=-\ch_3^\beta(A)
 +(s+1/6)\alpha^2\ch_1^\beta(A)
 +i\bigl(\ch_2^\beta(A)-\alpha^2\ch_0(A)/2\bigr).
\]
Substitution gives
\begin{equation}\label{eq:bridgelandcharge}
\begin{aligned}
 Z_{\beta,\alpha,s}(v)
 ={}&-15-16\beta+\frac83\beta^3
      -16(s+1/6)\alpha^2\beta\\
 &\hspace{15mm}+8i(\beta^2-\alpha^2-2).
\end{aligned}
\end{equation}
Fix $s>1/3$. In the notation of \cite[(21) and Theorems~4.15,
7.4]{JLMM}, we have $3f_2-g_2=6s-2>0$. By
\eqref{eq:bridgelandcharge} the equation of $\Theta_v$ is
$\alpha^2=\beta^2-2$. Since $\Pic(X)=\ZZ H$, the fixed-class
chamber theorem gives a threshold $\beta_*<-2$ such that the region
$\beta<\beta_*$, $\alpha^2>\beta^2-2$ lies in the PT chamber.
Here $\alpha>1/2$, which implies the inequality
of Shengxuan Liu \cite[Theorem~2.15]{SLiu}
\[
 \alpha^2+(\beta-\lfloor\beta\rfloor-1/2)^2>1/4.
\]
With Liu's parameters $b=0$ and $a=(s+1/6)\alpha^2$, the second
inequality is $a>\alpha^2/6+|b|\alpha/2$, which also holds.

We take the Bridgeland representative of phase in $(0,1]$.
The bound is uniform for this class. Since stability in a family
is tested on geometric fibres and shift commutes with derived
base change, the shift and its inverse identify the two stable
moduli functors at each such parameter point. Thus
\[
 M^{\PT}(v)\simeq M_{\sigma_{\beta,\alpha,s}}(-v).
\]
Indeed \eqref{eq:bridgelandcharge} has negative imaginary part
on $v$ in this region, as required for the representative $E[1]$
of class $-v$ in the standard heart. Shifting the heart and the
charge together instead retains class $v$.

\Needspace{14\baselineskip}
\section{Further questions}

For distinct factors in type C, fix $y\in|C_1|\cap|C_2|$.
What is the scheme-theoretic intersection of the images of
$\PP(W_{12,y})$ and $\PP(W_{21,y})$ at the point with split
underlying sheaf? The finite covers leave this question open.
Other questions concern the components of $M$, their virtual
invariants and effective bounds for the chamber threshold
$\beta_*$ and the exponent $b$ in
Theorem~\ref{thm:main}.

Lowering $\chi(v)$ increases the length allowed by
\eqref{eq:budget}. One would then have to account for defects of
greater length as well as possible zero-dimensional modifications
of the rank-one factors. Can one construct proper parameter spaces
covering the stable objects in these fibres and compute the
determinant on them?

\section*{Contribution and verification statement}
Bingyu Xia identified the problem in conversation with an AI
system and directed the investigation. Xia checked and understood
the research question and the statement of the main theorem
(Theorem~\ref{thm:main}). This human review did not extend to the proofs.

AI systems developed the mathematical arguments, wrote and revised
the manuscript, and reviewed the proofs and references. Separate
computations checked numerical identities. The proofs have not
been formally verified.

\medskip
\noindent\textit{License.} This work is licensed under the
\href{https://creativecommons.org/licenses/by-sa/4.0/}{Creative Commons
Attribution-ShareAlike 4.0 International License (CC BY-SA 4.0)}.

\end{document}